\documentclass[10pt]{amsart}
\usepackage[a4paper,margin=2.3cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\A}{\mathcal A}
\newcommand{\C}{\mathcal C}
\newcommand{\LL}{\mathcal L}
\newcommand{\companiontag}{5b-equality-ouahchi-v1}
\newcommand{\companion}{\url{https://github.com/fortunto2/discovery-lab-results/tree/\companiontag/results/5b-equality-ouahchi}}

\title[Equality cases of Ouahchi's transversal inequality]{Equality cases of Ouahchi's transversal inequality\\ for linear $F_7$-free 3-graphs}
\author{Rustam Salavatov}
\address{SuperDuperAI Corp. (a public benefit corporation), USA}
\thanks{ORCID 0009-0002-1620-1897. Version 1.}

\date{24 December 2026}
\begin{document}

\begin{abstract}
A.~Ouahchi proved that $15\tau\le 3n+4m+2c$ for every linear 3-uniform hypergraph with no copy of $F_7$, where $n$, $m$, $c$ and
$\tau$ are the numbers of vertices, edges and components and the transversal number. He listed the connected equality
cases with at most 10 vertices. We describe all of them. There are exactly 16 indecomposable ones: the
single edge, five with $(n,m,\tau)=(10,7,4)$ and ten with $(17,13,7)$. A connected hypergraph in the class attains
equality if and only if it is a tree of copies of these 16, joined by edges that meet three different parts in one vertex each.
The proof reduces the problem to three gluing operations, and a computer search shows that these operations close
after 16 graphs. As a corollary, using a theorem formalized by Pan Arabica Systems, the inequality $13\tau\le 3n+3m+1$ for
connected sparse graphs in the class is attained by exactly the same 16 graphs.
\end{abstract}

\maketitle

\section{Results}

A \emph{3-graph} is a finite 3-uniform hypergraph; isolated vertices are allowed. It is \emph{linear} if two distinct edges share at most one
vertex. Let $F_7$ be the 3-graph with vertices $1,\dots,6,u$ and edges $123$, $456$, $u14$, $u25$, $u36$. Let $\A$ be the class of
linear 3-graphs with no subgraph isomorphic to $F_7$. For $H\in\A$ let $n,m,c$ be the numbers of vertices, edges and components, an isolated vertex
being a component, and let $\tau$ be the minimum size of a transversal, a vertex set that meets every edge. Put
\[
 \Phi(H)=3n+4m+2c-15\tau .
\]
$\Phi$ is additive over components. An isolated vertex has $\Phi=5$ and a single edge has $\Phi=0$.

\begin{theorem}[Ouahchi~\cite{Ou}]\label{thm:ou}
$\Phi(H)\ge0$ for every $H\in\A$.
\end{theorem}

Ouahchi's proof is formalized in Lean~\cite{OuLean}. He uses it to show that every $(4,5)$-set $A$ of reals contains a Sidon subset with at least $8|A|/15$
elements (Erd\H{o}s problem 757~\cite{erdos}). He also shows that the inequality is sharp. His
examples are the single edge, trees of single edges joined by edges, five graphs with $(n,m,\tau)=(10,7,4)$ and one graph made of three copies of one of
these joined by an edge. He states that among connected graphs with at most 10 vertices there are no others~\cite[Section~7]{Ou}. We complete the list.

Call a connected 3-graph in $\A$ with $\Phi=0$ \emph{tight}. A \emph{splitting edge} of a connected $H$ is an edge $f$ such that $H-f$ has three
components. A tight graph is \emph{primitive} if it is a single edge or has no splitting edge.

\begin{theorem}\label{thm:main}
Up to isomorphism there are exactly $16$ primitive graphs: the single edge, five graphs with $(n,m,\tau)=(10,7,4)$ and ten graphs with
$(17,13,7)$, listed in Table~\ref{tab:list}. A 3-graph $H\in\A$ is tight if and only if it arises from a disjoint union of $2J+1$ primitive graphs by adding $J\ge0$ edges, one at a time,
each meeting three different components in one vertex each. In that case $2\tau-m=J+1$.
\end{theorem}

Let $\C$ be the class of $H\in\A$ that are \emph{sparse}: every nonempty set $S$ of edges covers at least $|S|+2$ vertices.
The 3-graph of three-term progressions of a $(4,5)$-set belongs to $\C$~\cite{GL,MT}. In earlier work~\cite{census} we studied the inequality
$13\tau\le 3n+3m+c$ on $\C$, which was proved by R.~Iqbal~\cite{Iq}. We knew 16 connected graphs in $\C$ that attain it.

\begin{corollary}\label{cor:j13}
A connected $H\in\C$ satisfies $13\tau=3n+3m+1$ if and only if it is one of the $16$ graphs of Theorem~\ref{thm:main}.
\end{corollary}

The corollary uses one more external result: $11\tau\le3n+2m$ for every $H\in\C$ without isolated vertices. H.~Turcotte proposed this inequality~\cite{Tu}, and Pan Arabica Systems
proved it in Lean~\cite{Pan}. We replayed that proof with independent tools~\cite{replay}.

\begin{proof}[Proof of Corollary~\ref{cor:j13} from Theorem~\ref{thm:main}]
Let $13\tau=3n+3m+1$ and $k=2\tau-m$. Then $H$ is not a single vertex, so it has no isolated vertex. We have $\Phi(H)=1-k$, so $k\le1$ by Theorem~\ref{thm:ou}. Also $3n+2m-11\tau=k-1$, so $k\ge1$. Hence $\Phi(H)=0$ and
$2\tau-m=1$, that is, $J=0$ in Theorem~\ref{thm:main}. Conversely, a primitive graph has $\Phi=0$ and $2\tau-m=1$, so $13\tau=3n+3m+1$, and all 16 graphs are in $\C$; this was checked
over all nonempty sets of edges of each graph.
\end{proof}

\begin{table}[t]
\centering\footnotesize
\begin{tabular}{@{}r@{\quad}l@{}}
\multicolumn{2}{@{}l}{$(n,m,\tau)=(3,1,1)$}\\
1 & $abc$\\
\multicolumn{2}{@{}l}{$(n,m,\tau)=(10,7,4)$}\\
2 & $abd\;aci\;bfi\;cfh\;dgi\;egj\;ehi$\\
3 & $abd\;aci\;bfi\;cfh\;dgh\;egj\;ehi$\\
4 & $abe\;afi\;bgi\;cdj\;cfh\;dgh\;ehi$\\
5 & $abd\;aci\;bfj\;cfh\;dgj\;egi\;ehj$\\
6 & $abd\;aci\;bfj\;chj\;dgi\;efh\;egj$\\
\multicolumn{2}{@{}l}{$(n,m,\tau)=(17,13,7)$}\\
7 & $abc\;adf\;bef\;cgj\;deg\;fgh\;hij\;ikq\;jlq\;kmo\;lnp\;mnq\;opq$\\
8 & $abc\;adf\;bef\;cgh\;deg\;fgj\;hij\;ikq\;jlq\;kmo\;lnp\;mnq\;opq$\\
9 & $abc\;adf\;bef\;cgh\;deg\;fgj\;hij\;ikl\;jlq\;kmo\;lnp\;mnq\;opq$\\
10 & $abc\;adf\;bef\;cgh\;deg\;fgj\;hij\;ilq\;jkl\;kmo\;lnp\;mnq\;opq$\\
11 & $abc\;adf\;bef\;cgj\;deg\;fgh\;hij\;ilq\;jkl\;kmo\;lnp\;mnq\;opq$\\
12 & $abc\;adg\;beg\;cfg\;deh\;fij\;ghj\;ikq\;jlq\;kmo\;lnp\;mnq\;opq$\\
13 & $abc\;ade\;bdf\;cdg\;egh\;fgj\;hij\;ikq\;jlq\;kmo\;lnp\;mnq\;opq$\\
14 & $abc\;ade\;bdf\;cdg\;egh\;fgj\;hij\;ikl\;jlq\;kmo\;lnp\;mnq\;opq$\\
15 & $abc\;ade\;bdf\;cdg\;egh\;fgj\;hij\;ilq\;jkl\;kmo\;lnp\;mnq\;opq$\\
16 & $abc\;ade\;bdf\;cdg\;egh\;fgj\;hij\;ikm\;jlm\;kno\;lnp\;mnq\;opq$\\
\end{tabular}

\medskip
\caption{The primitive graphs. A string such as $abc$ is an edge.}\label{tab:list}
\end{table}

\section{Preliminary lemmas}

All graphs below are in $\A$, which is closed under taking subgraphs. A \emph{$\tau$-set} is a transversal of minimum size. A vertex is \emph{used} in $P$ if it lies in some $\tau$-set of $P$. Two distinct vertices
are \emph{compatible} in $P$ if some $\tau$-set contains both, and \emph{adjacent} if some edge does. A \emph{leaf} is a vertex of degree 1. A component is \emph{nontrivial} if it has an edge.

\begin{lemma}\label{l:unused}
Let $w$ have degree $d\ge1$ in a connected $P$ and be unused. Let $P-w$ have $r$ nontrivial and $i$ isolated components, and let $\Phi'$ be the sum of $\Phi$ over the nontrivial ones.
Then $r+i\le2d$ and $\Phi(P)=\Phi'+5+4d-2r+3i\ge5$.
\end{lemma}
\begin{proof}
Each component of $P-w$ contains one of the $2d$ neighbours of $w$. Since $w$ is unused, $\tau(P-w)=\tau(P)$, so $\Phi(P)=\Phi(P-w)+3+4d+2-2(r+i)$, and $\Phi(P-w)=\Phi'+5i$. Finally $4d-2r+3i\ge5i\ge0$.
\end{proof}

A vertex $w$ of a connected $P$ is a \emph{cut vertex} if $P=P_1\cup P_2$, where $P_1$ and $P_2$ are connected, have nonempty edge sets and share exactly the vertex $w$.

\begin{lemma}\label{l:cut}
In that situation $\Phi(P)=\Phi(P_1)+\Phi(P_2)-5+15\delta$, where $\delta=1$ if $w$ is used in both $P_1$ and $P_2$, and $\delta=0$ otherwise.
\end{lemma}
\begin{proof}
$\tau(P)=\tau(P_1)+\tau(P_2)-\delta$, and $n$ and $c$ each drop by one.
\end{proof}

Let $v$ be a vertex of degree $d$ in $P$. The \emph{ends} at $v$ are its $2d$ neighbours; they are distinct by linearity. The two ends in one edge at $v$ form a \emph{pair}.

\begin{lemma}\label{l:del}
Let $P$ be connected without cut vertices, and let $v$ have degree $d\ge1$. Let $P-v$ have nontrivial components $P_1,\dots,P_r$ and $i$ isolated ones. Every $P_j$ contains at least two ends, so $2r+i\le2d$, and
\[
 \Phi(P)=\sum_j\Phi(P_j)+4d-10-2r+3i+15\varepsilon,\qquad \varepsilon=\tau(P-v)+1-\tau(P)\in\{0,1\}.
\]
\end{lemma}
\begin{proof}
A nontrivial component with only one end $a$ would make $a$ a cut vertex. The rest is a count.
\end{proof}

\begin{lemma}\label{l:ident}
Let $x,y$ be nonadjacent and incompatible in a connected $P$, and suppose that the 3-graph $P/xy$ obtained by identifying $x$ and $y$ is in $\A$ and has $m(P)$ edges. Then $\Phi(P)\ge3$.
\end{lemma}
\begin{proof}
A transversal $T$ of $P/xy$ that avoids the new vertex is a transversal of $P$. If $T$ contains it, then $T$ lifts to a transversal of $P$ of size $|T|+1$ that contains $x$ and $y$, so $|T|+1\ge\tau(P)+1$. Hence $\tau(P/xy)\ge\tau(P)$, and
$0\le\Phi(P/xy)\le\Phi(P)-3$.
\end{proof}

\begin{lemma}\label{l:deg2}
A tight $P$ without cut vertices and with all degrees at most $2$ is a single edge.
\end{lemma}
\begin{proof}
Let $G$ be the graph whose nodes are the edges of $P$ and whose edges are the vertices of degree 2 of $P$. It is simple by linearity, connected, of maximum degree at most 3, and bridgeless, since a bridge would be a cut vertex of $P$.
Let $\ell$ be the number of leaves of $P$. Then $n=3m-|E(G)|$ and $2|E(G)|=3m-\ell$. A transversal of $P$ corresponds to a cover of the nodes of $G$ by edges and single nodes, so $\tau=m-\nu(G)$, where $\nu(G)=(m-\mathrm{def})/2$ is the matching number. This gives
$\Phi(P)=m+\tfrac32\ell+2-\tfrac{15}2\,\mathrm{def}$. By the Berge--Tutte formula~\cite{LP} there is a node set $S$ with $\mathrm{def}=q-|S|$, where $q$ is the number of odd components of $G-S$.

If $\mathrm{def}=0$ then $\Phi(P)>0$. If $\mathrm{def}=1$ then $m$ is odd, so $\ell$ is odd and $\Phi(P)=m+\frac32\ell-\frac{11}2$. This is $0$ for $m=1$, at least $2$ for $m=3$ (where $|E(G)|\le3$ and $\ell\ge3$), and at least $1$ for $m\ge5$.
If $\mathrm{def}\ge2$ then $S\neq\emptyset$. Each odd component is joined to $S$ by at least two edges. If it is joined by exactly two, then it has a node of degree at most 2 in $G$ by parity, that is, an edge of $P$ with a leaf. Let $q_2$ be the number of
such components. Then $2q_2+3(q-q_2)\le3|S|$, so $\mathrm{def}\le q_2/3$. Since $\ell\ge q_2$ and $m\ge q_2$, we get $\Phi(P)\ge2$.
\end{proof}

\section{Trees of tight graphs}\label{sec:trees}

By Lemma~\ref{l:unused} every vertex of a tight graph is used.

\begin{proposition}\label{p:split}
A tight graph that is not primitive has a splitting edge $f$ such that the three components of $H-f$ are tight. A primitive graph has no cut vertex. Conversely, let $f$ meet three disjoint tight graphs in one vertex each. Then their union with $f$ is tight, and its transversal number is the sum of the three.
\end{proposition}
\begin{proof}
Let $f=abc$ be a splitting edge of a connected $H\in\A$ and let $H_a,H_b,H_c$ be the components of $H-f$. Then
\begin{equation}\label{eq:split}
\Phi(H)=\Phi(H_a)+\Phi(H_b)+\Phi(H_c)-15\bigl(\tau(H)-\tau(H-f)\bigr).
\end{equation}
Let $H$ be tight. If one of $a,b,c$ is used in its component, then $\tau(H)=\tau(H-f)$ and all three components are tight by Theorem~\ref{thm:ou}. Otherwise $\tau(H)=\tau(H-f)+1$, each of the three terms is at least 5 (Lemma~\ref{l:unused}, or an isolated vertex), and so each is $5$. Since $H$ is not a single
edge, we may take $H_a$ nontrivial. Lemma~\ref{l:unused} gives $0=\Phi'+(4d-2r-2i)+5i$ with nonnegative terms. So $i=0$, $r=2d$ and $\Phi'=0$: the $2d$ neighbours of $a$ in $H_a$ lie in $2d$ different components of $H_a-a$, and all of these are tight.
Take an edge $ast$ of $H_a$. The components of $H-ast$ are the component of $H_a-a$ that contains $s$, the one that contains $t$, and the rest. So $ast$ is a splitting edge, $s$ is used in its tight component, and we are in the first case.

If a tight $H$ has a cut vertex $w$, then $\Phi(P_1)+\Phi(P_2)=5-15\delta$ in Lemma~\ref{l:cut}. So $\delta=0$, $w$ is unused in one part, say $P_1$, and $\Phi(P_1)=5$, $\Phi(P_2)=0$. As above, any edge $wst$ of $P_1$ is a splitting edge of $H$. In particular $H$ is not a single edge, so it is not primitive.

For the converse, the union is linear. A copy of $F_7$ in it would contain $f$. But $F_7$ minus any edge is connected and contains all seven vertices, so the three vertices of $f$ would lie in one component of $H-f$. So the union is in $\A$. All vertices of tight graphs are used, so $\tau(H)=\tau(H-f)$, and~\eqref{eq:split} gives $\Phi(H)=0$.
\end{proof}

Repeating the first statement, we write every tight $H$ as a tree of $J$ \emph{connectors} and $2J+1$ primitive \emph{pieces}, where $\tau(H)$ is the sum of the transversal numbers of the pieces. Together with the converse this proves the second statement of Theorem~\ref{thm:main}. The third follows once every primitive
graph is known to have $2\tau-m=1$, since then $2\tau(H)-m(H)=(2J+1)-J$. We fix one such decomposition for every tight graph. A \emph{leaf piece} is a piece that meets exactly one connector. If $J\ge1$, there are at least $J+2$ leaf pieces, because $2J+1$ pieces share $3J$ incidences with connectors.

\begin{lemma}[Hall]\label{l:hall}
Let $U$ be a disjoint union of tight graphs, and let $Q_1,\dots,Q_s$ be sets of vertices of $U$. Consider the constraints consisting of the connectors of $U$ and the sets $Q_j$, and say that a constraint \emph{touches} the pieces that contain one of its vertices. If no $\tau$-set of $U$ meets all of $Q_1,\dots,Q_s$, then for some $j,s'$ there are $j$ connectors
and $s'\ge1$ of the sets $Q$ that together touch at most $j+s'-1$ pieces. Moreover, $j\ge1$ connectors always touch at least $2j+1$ pieces.
\end{lemma}
\begin{proof}
If the constraints have distinct representatives among the pieces they touch, choose in each representing piece a $\tau$-set that contains a vertex of its constraint. This is possible since all vertices of pieces are used. With arbitrary $\tau$-sets in the other pieces we get a $\tau$-set of $U$ that meets all $Q_j$. So Hall's condition fails.
Any $j\ge1$ connectors form a forest with $t\ge1$ trees and touch $2j+t$ pieces. Therefore $s'\ge1$.
\end{proof}

\begin{lemma}\label{l:samepiece}
If two vertices of a tight graph are incompatible, then they lie in one piece and are incompatible there.
\end{lemma}
\begin{proof}
Let $x,y$ lie in different pieces and take $Q_1=\{x\}$, $Q_2=\{y\}$. If $x,y$ were incompatible, some $j$ connectors and $s'\in\{1,2\}$ of these sets would touch at most $j+s'-1\le j+1$ pieces. For $j\ge1$ they touch at least $2j+1>j+1$ pieces, and for $j=0$ they touch $s'$ pieces. So $x,y$ are compatible.
If $x,y$ lie in one piece $Q$ and are compatible in it, use a $\tau$-set of $Q$ with both. Any $j\ge1$ connectors touch at least $2j\ge j$ pieces other than $Q$, so they have distinct representatives outside $Q$.
\end{proof}

\section{Degrees in a primitive graph}

\begin{proposition}\label{p:types}
Let $H$ be primitive and not a single edge. Then $H$ has a vertex of degree at least $3$, and every such vertex $v$ is of one of three types. In all of them $\tau(H)=\tau(H-v)+1$ and $H-v$ has no isolated vertex.
\begin{itemize}
\item[(T1)] $v$ has degree $3$ and $H-v$ is tight.
\item[(T2)] $v$ has degree $3$ and $H-v$ has two components, whose $\Phi$ have sum $2$.
\item[(T3)] $v$ has degree $4$ and $H-v$ has three components, all tight.
\end{itemize}
\end{proposition}
\begin{proof}
$H$ has no cut vertex (Proposition~\ref{p:split}), so Lemma~\ref{l:deg2} gives a vertex of degree $d\ge3$. In Lemma~\ref{l:del}, $2r+i\le2d$ gives $4d-2r+3i\ge2d+4i\ge6$, so $\varepsilon=0$ and $\sum\Phi(P_j)=10-4d+2r-3i\ge0$. Hence $4d-10+3i\le2r\le2d-i$, that is, $d\le5-2i$. For $i=1$ we would have $d=3$ and $5\le2r\le5$. So $i=0$ and
$(d,r)$ is $(5,5)$, $(4,4)$, $(4,3)$, $(3,3)$, $(3,2)$ or $(3,1)$, with $\sum\Phi(P_j)=0,2,0,4,2,0$.

Let $d=r$. Every component has exactly two ends. The multigraph whose nodes are the components and whose edges are the pairs at $v$ is 2-regular, where a loop counts twice. Orient its cycles. This selects one end from every pair and one end in every component. Since $\Phi(P_j)<5$, all ends are used in their components (Lemma~\ref{l:unused}), so some $\tau$-set of $H-v$ contains all selected ends.
It meets every edge at $v$, so $\tau(H)=\tau(H-v)$, a contradiction.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=.8,every node/.style={font=\scriptsize},pt/.style={circle,fill,inner sep=1.1pt}]
\foreach \X/\lab in {0/{(2,4)},6.2/{(1,1,1)},12.4/{(2,1,0)}}{
 \begin{scope}[xshift=\X cm]
 \draw[rounded corners=6pt] (-2.2,-1.2) rectangle (-1.1,1.2); \draw[rounded corners=6pt] (1.1,-1.2) rectangle (2.2,1.2);
 \node at (-1.65,-1.5) {$P_1$}; \node at (1.65,-1.5) {$P_2$}; \node[pt,label=below:$v$] at (0,0) {}; \node at (0,-1.5) {\lab};
 \end{scope}}
\begin{scope}
 \node[pt,label=left:$a_1$] (a) at (-1.4,.7){}; \node[pt,label=left:$a_2$] (b) at (-1.4,-.5){};
 \node[pt,label=right:$x_1$] (x) at (1.4,.9){}; \node[pt,label=right:$x_2$] (y) at (1.4,.4){};
 \node[pt,label=right:$y_1$] (p) at (1.4,-.3){}; \node[pt,label=right:$y_2$] (q) at (1.4,-.8){};
 \draw (a)--(0,0)--(x) (b)--(0,0)--(y); \draw (0,0)--(p)--(q);
\end{scope}
\begin{scope}[xshift=6.2cm]
 \foreach \i/\h in {1/.8,2/.1,3/-.6}{\node[pt,label=left:$a_\i$] (a) at (-1.4,\h){}; \node[pt,label=right:$x_\i$] (x) at (1.4,\h){}; \draw (a)--(0,0)--(x);}
\end{scope}
\begin{scope}[xshift=12.4cm]
 \node[pt,label=left:$a_1$] (a) at (-1.4,.8){}; \node[pt,label=left:$a_2$] (b) at (-1.4,.2){}; \node[pt,label=left:$a_3$] (c) at (-1.4,-.6){};
 \node[pt,label=right:$x_1$] (x) at (1.4,.8){}; \node[pt,label=right:$x_2$] (y) at (1.4,-.1){}; \node[pt,label=right:$x_3$] (z) at (1.4,-.7){};
 \draw (0,0)--(b)--(a); \draw (c)--(0,0)--(x); \draw (0,0)--(y)--(z);
\end{scope}
\end{tikzpicture}
\caption{The three patterns of ends at a vertex of type (T2). Each line through or from $v$ is an edge.}\label{fig:patterns}
\end{figure}

\begin{lemma}\label{l:T2}
Let $v$ be of type \textup{(T2)} with components $P_1,P_2$. Up to exchanging $P_1$ and $P_2$, the ends at $v$ form one of three patterns (Figure~\ref{fig:patterns}).
\begin{itemize}
\item[\textup{(2,4)}] The edges at $v$ are $va_1x_1$, $va_2x_2$, $vy_1y_2$ with $a_1,a_2\in P_1$ and the other ends in $P_2$. Then $a_1,a_2$ are incompatible in $P_1$, and each $x_i$ is incompatible with each $y_j$ in $P_2$. Let $H'$ arise from $H$ by replacing $P_1$ with one edge $a_1a_2l$, where $l$ is a new vertex.
\item[\textup{(1,1,1)}] The edges are $va_ix_i$ for $i=1,2,3$, with $a_i\in P_1$ and $x_i\in P_2$. The $a_i$ are pairwise incompatible in $P_1$, and so are the $x_i$ in $P_2$. The triples $a_1a_2a_3$ and $x_1x_2x_3$ are not both edges. If $x_1x_2x_3$ is not an edge, let $H'$ arise from $H$ by replacing $P_1$ with the single edge $a_1a_2a_3$.
\item[\textup{(2,1,0)}] The edges are $va_1a_2$, $va_3x_1$, $vx_2x_3$ with $a_i\in P_1$ and $x_i\in P_2$. Let $H_1$ be the union of $P_1$ and the edges $va_1a_2$, $va_3x_1$, and let $H_2$ be the union of $P_2$ and the edges $va_3x_1$, $vx_2x_3$.
\end{itemize}
In the first two patterns $H'\in\A$ and $\Phi(H')=-\Phi(P_1)$. In the third, $\Phi(H_j)=\Phi(P_j)-1$ for $j=1,2$.
\end{lemma}
\begin{proof}
Each component has at least two ends. If one has exactly two, they are not a pair, since otherwise $v$ would be a cut vertex. This gives the three patterns. By Lemma~\ref{l:unused} all ends are used in their components, as $\Phi(P_j)\le2$. No $\tau$-set of $H-v$ meets all edges at $v$. The incompatibilities in the first two patterns follow. In pattern (2,4), a $\tau$-set of $P_1$ with $a_1,a_2$ and one of $P_2$ with $y_1$ would meet all edges at $v$, and so would one of $P_2$ with $x_i,y_j$ and one of $P_1$ with $a_{3-i}$.
In pattern (1,1,1) the same holds for a $\tau$-set with two of the $a_i$ and one with the third $x_i$, and with the roles exchanged.

\emph{Patterns (2,4) and (1,1,1).} If $a_1a_2a_3$ and $x_1x_2x_3$ are both edges, they form an $F_7$ with $v$. The graph $H'$ is linear. All degrees in $F_7$ are at least 2, so in pattern (2,4) no $F_7$ contains the edge $a_1a_2l$. In pattern (1,1,1) an $F_7$ in $H'$ must contain $a_1a_2a_3$, hence also the three edges at $v$, so $v$ is its vertex
of degree 3 and $x_1x_2x_3$ is its fifth edge, which is excluded. So $H'\in\A$.

We claim that $\tau(H')=\tau(P_2)+2$. The set $\{v,a_1\}$ and a $\tau$-set of $P_2$ show $\le$. A transversal with $v$ has at least $1+1+\tau(P_2)$ elements. Consider one without $v$. In pattern (2,4) it contains some $y_j$. If it also contains some $x_i$, it has at least $\tau(P_2)+1$ elements in $P_2$ and one in the new edge. If not, it contains $a_1$ and $a_2$. In pattern (1,1,1) let it contain $s\ge1$ of
the $a_i$. If $s\ge2$ we are done. If $s=1$ it contains two of the $x_i$ and has at least $\tau(P_2)+1$ elements in $P_2$. This proves the claim. Since $\tau(H)=\tau(P_1)+\tau(P_2)+1$, we get $\tau(H)-\tau(H')=\tau(P_1)-1$ and
\[
 \Phi(H)-\Phi(H')=3(n(P_1)-3)+4(m(P_1)-1)-15(\tau(P_1)-1)=\Phi(P_1).
\]

\emph{Pattern (2,1,0).} If $a_3$ and $a_1$ (or $a_2$) were compatible in $P_1$, a $\tau$-set of $P_1$ with both and a $\tau$-set of $P_2$ with $x_2$ would meet all edges at $v$. So $a_3$ is incompatible with $a_1$ and $a_2$. A transversal of $H_1$ that avoids $v$ and $x_1$ contains $a_3$ and one of $a_1,a_2$. So $\tau(H_1)=\tau(P_1)+1$, and
$\Phi(H_1)=\Phi(P_1)+6+8-15$. The argument for $H_2$ is the same.
\end{proof}

\section{Three operations}\label{sec:ops}

Let $\LL$ be a set of primitive graphs. Consider the following ways to build a graph in $\A$ from members of $\LL$. All members are taken as vertex-disjoint copies, and repetition is allowed.
\begin{itemize}
\item[(O1)] Join three members by a connector, add a new vertex $v$ and three edges at $v$ whose six other vertices are distinct and lie in the three members, at least one in each. They may be vertices of the connector.
\item[(O2)] Take three disjoint members, add a new vertex $v$ and four edges at $v$ whose eight other vertices are distinct and lie in the three members, at least two in each.
\item[(O3)] Take members $D,C\in\LL$, possibly equal, neither a single edge. Remove an edge from $D$ and identify its three vertices with three distinct vertices of $C$, in any order.
\end{itemize}

\begin{proposition}\label{p:ops}
Let $H$ be primitive and not a single edge, and let $v$ be a vertex of degree at least $3$. We say that $H$ \emph{comes from} an operation if it arises by it from primitive graphs with smaller $n+m$.
\begin{itemize}
\item[(i)] If $v$ has type \textup{(T1)}, then $H$ comes from \textup{(O1)}, or $H-v$ is primitive.
\item[(ii)] If $v$ has type \textup{(T3)}, then $H$ comes from \textup{(O2)}.
\item[(iii)] If $v$ has type \textup{(T2)} and $H$ does not come from \textup{(O3)}, then the pattern is \textup{(2,4)} or \textup{(1,1,1)}, and with a suitable numbering of the components
\begin{itemize}
\item[(R1)] in pattern \textup{(2,4)}, $P_1$ is the single edge $a_1a_2l$ with $l$ a leaf of $H$;
\item[(R2)] in pattern \textup{(1,1,1)}, $P_1$ is the single edge $a_1a_2a_3$, and $x_1x_2x_3$ is not an edge.
\end{itemize}
\end{itemize}
\end{proposition}
\begin{proof}
Throughout, a leaf piece of a component of $H-v$ contains an end, since otherwise $H$ would have a cut vertex. For the same reason a tight component of $H-v$ contains at least two ends if $H-v$ is disconnected.

\emph{Type (T1).} Let $H-v$ have $J$ connectors. No $\tau$-set of $H-v$ meets the three pairs at $v$. By Lemma~\ref{l:hall} some $j$ connectors and $s\ge1$ pairs touch at most $j+s-1$ pieces. If $j\ge1$, then $2j+1\le j+s-1$ gives $j\le s-2$, so $s=3$, $j=1$, and all ends lie in the three pieces of one connector. If $j=0$, then either $s=2$ and two
pairs lie in one piece, or $s=3$ and all pairs lie in at most two pieces. So at most 3 pieces contain ends. If $J\ge1$, there are at least $J+2$ leaf pieces, so $J=1$, and all three pieces are leaf pieces. This is (O1). If $J=0$, then $H-v$ is primitive.

\emph{Type (T3).} Let the three components have $J$ connectors in total, and suppose that $g\ge1$ of them have a connector. The number $t$ of pieces that contain ends is at least $(J+2g)+(3-g)=J+3+g$. Lemma~\ref{l:hall} gives $j$ connectors and $s\ge1$ of the four pairs that touch at most $j+s-1$ pieces. The other $4-s$ pairs touch at most $8-2s$ more, so $t\le j+7-s$.
If $s=4$, then $t\le J+3$, a contradiction. If $s=3$, then $J+3+g\le j+4$, so $g=1$ and $j=J\ge1$. Then $2j+1\le j+2$ gives $J=1$, and three pairs lie in the component with the connector. The fourth pair has two ends, but the other two components need four. If $s=2$, then $2j+1\le j+1$ is impossible for $j\ge1$, so $j=0$ and two pairs lie in one piece $Q$. Now $t\le5$ gives $J=g=1$. Four ends
remain. If $Q$ is a component of $H-v$, they must serve three leaf pieces and a component that needs two ends. If $Q$ is one of the three leaf pieces, they must serve the other two and two components that need two each. Both are impossible. If $s=1$, then at most $j$ pieces are touched, which is impossible. So $g=0$, and this is (O2).

\emph{Type (T2), patterns (2,4) and (1,1,1).} In pattern (1,1,1) one of the triples $a_1a_2a_3$, $x_1x_2x_3$ is not an edge; number the components so that $x_1x_2x_3$ is not an edge. Suppose that $P_1$ is not a single edge. By Lemma~\ref{l:T2} and Theorem~\ref{thm:ou}, $0\le\Phi(H')=-\Phi(P_1)\le0$. So $P_1$ and $H'$ are tight, and they are smaller than $H$. The ends in $P_1$ are pairwise incompatible in $P_1$,
so they lie in one piece of $P_1$ (Lemma~\ref{l:samepiece}). If $P_1$ had a connector, another leaf piece would contain no end. So $P_1$ is primitive. The graph $H'$ is not a single edge. Let $f$ be a splitting edge of $H'$. It is not the new edge, since deleting that edge leaves $a_1$ and $a_2$ joined through $v$. So all ends in $P_1$ stay in one component of $H'-f$, and $f$ is a splitting edge of $H$, a contradiction. So $H'$ is primitive, and $H$ arises from
$D=H'$ and $C=P_1$ by (O3); in pattern (2,4) the vertex $l$ is identified with any third vertex of $P_1$. If $P_1$ is a single edge, then it contains all its ends. This gives (R1) and (R2).

\emph{Type (T2), pattern (2,1,0).} By Lemma~\ref{l:T2} and Theorem~\ref{thm:ou}, $\Phi(P_1),\Phi(P_2)\ge1$. Their sum is 2, so $H_1$ and $H_2$ are tight. They are smaller than $H$ and share exactly the edge $e=va_3x_1$. So $H$ arises from $D=H_2$ by replacing $e$ with $C=H_1$, and we must show that $H_1$ and $H_2$ have no splitting edge. By symmetry consider an edge $f$ of $H_1$.
If $f=va_1a_2$, then $H_1-f$ is connected. If $f=e$, then $H_1-f$ has two components. If $f\in P_1$ and $H_1-f$ has three components, then $e$ lies in one of them, and adding the connected graph $H_2\supset e$ shows that $f$ is a splitting edge of $H$, a contradiction.
\end{proof}

\section{The remaining graphs}\label{sec:rest}

Let $T$ and $Z$ be the 3-graphs on $0,\dots,9$ with edges
\begin{align*}
 T&:\ 123,\ 014,\ 025,\ 036,\ 489,\ 579,\ 678, &
 Z&:\ 456,\ 025,\ 036,\ 014,\ 127,\ 138,\ 789 .
\end{align*}
They are the graphs 6 and 4 of Table~\ref{tab:list}.

\begin{proposition}\label{p:rest}
Let $H$ be primitive and not a single edge. Suppose that $H$ has no vertex of type \textup{(T1)} or \textup{(T3)} and does not come from \textup{(O3)}. Then $H\cong T$, $H\cong Z$, or
there are a primitive proper subgraph $Q$ of $H$ and vertices $y,b,b'$ of $Q$ such that $b,b'$ are nonadjacent and $y$ is incompatible in $Q$ with both $b$ and $b'$.
\end{proposition}

Every vertex of degree at least 3 in $H$ now has degree 3 and type (T2), in pattern (2,4) with (R1) or in pattern (1,1,1) with (R2). In both cases $\Phi(P_1)=0$ and $\Phi(P_2)=2$. We refer to this as $(\ast)$. $H$ has no cut vertex. If $W$ is a subgraph of $H$, an \emph{attachment} of $W$ is a vertex of $W$ that lies in an edge of $H$ outside $W$. A
nontrivial component of $W$, with $W\ne H$, has at least two attachments.

\subsection{A vertex of pattern (2,4)}
Let the edges at $v$ be $va_1x_1$, $va_2x_2$, $vy_1y_2$, and let $P_1=a_1a_2l$. By linearity $y_1,y_2$ are nonadjacent in $P_2$.

\medskip\noindent\textbf{Case 1: $x_1,x_2$ are nonadjacent in $P_2$.} Let $K$ be $P_2$ with a new vertex $w$ and the edges $x_1x_2w$, $y_1y_2w$. It is linear. A transversal of $K$ without $w$ contains some $x_i$ and some $y_j$, so $\tau(K)\ge\tau(P_2)+1$ and $\Phi(K)\le\Phi(P_2)+3+8-15=-2$. By Theorem~\ref{thm:ou}, $K$ contains an $F_7$. All its degrees are at least 2, so it
contains both new edges, and $w$ has degree 2 in it. The automorphism group of $F_7$ is transitive on the six vertices of degree 2, so we may take $w=1$. The new edges are $123$ and $u14$, and $456$, $u25$, $u36$ are edges of $P_2$.

\emph{Case 1a: $\{x_1,x_2\}=\{2,3\}$ and $\{y_1,y_2\}=\{u,4\}$.} We may assume that $x_1=2$, $x_2=3$. Then $H$ contains the edges
\begin{equation}\label{eq:seven}
 vu4,\ u25,\ u36,\ 456,\ va_1\,2,\ va_2\,3,\ a_1a_2l .
\end{equation}
By $(\ast)$ $u$ has degree 3 and type (T2). In $H-u$ the vertices $4,5,6$ are joined, and so are $v,2,3$. So $u$ has pattern (1,1,1) with triples $456$ and $v23$. The second is not an edge, so by (R2) the edge $456$ is a whole component of $H-u$. Hence~\eqref{eq:seven} contains all edges of $H$ that meet $\{u,v,4,5,6,a_1,a_2,l\}$. Let $W$ be the rest of $H$. Its attachments
are $2$ and $3$, so either $W$ consists of the isolated vertices $2$ and $3$, or $W$ is connected and contains an edge. In the first case $H\cong Z$, by the map $u,v,4,2,3,5,6,a_1,a_2,l\mapsto0,1,4,2,3,5,6,7,8,9$.

In the second case $\Phi(H)=\Phi(W)+24+28-15(\tau(H)-\tau(W))$. If $2$ is used in $W$, a $\tau$-set of $W$ with $2$ and the vertices $a_2,6,4$ meet all edges, so $\Phi(H)\ge52-45>0$. The same holds for $3$ by symmetry. Let neither be used. Then $\tau(W-2)=\tau(W)$, so $\tau(W-2-3)\ge\tau(W)-1$. If $\tau(W-2-3)=\tau(W)-1$, a $\tau$-set of $W-2-3$ and
$2,3,4,a_1$ show that $\tau(H)\le\tau(W)+3$, and again $\Phi(H)>0$. Otherwise $\tau(W-2-3)=\tau(W)$. Let $e$ edges of $W$ meet $\{2,3\}$; none contains both. Deleting an edge adds at most two components, so $W-2-3$ has at most $1+2e-2$ components, and
\[
 \Phi(W)=\Phi(W-2-3)+6+4e+2-2c(W-2-3)\ge10 .
\]
Since $\{u,v,4,a_1\}$ meets all edges in~\eqref{eq:seven}, $\Phi(H)\ge10+52-60>0$. This contradicts tightness.

\emph{Case 1b: $\{x_1,x_2\}=\{u,4\}$ and $\{y_1,y_2\}=\{2,3\}$.} Then $u$ has degree 3 in $H$. In $H-u$ the edges $v23$, $456$, $a_1a_2l$ and the edge that joins $v$, $4$ and one of the $a_i$ connect all ends at $u$. So $H-u$ is connected, a contradiction to $(\ast)$.

\medskip\noindent\textbf{Case 2: $x_1x_2p$ is an edge of $P_2$ and $x_1,x_2$ have degree $2$ in $H$.} Possibly $p\in\{y_1,y_2\}$. Let $W=P_2-\{x_1,x_2\}$. The vertices $x_1,x_2$ are leaves of the connected graph $P_2$ in one edge, so $W$ is connected. It contains $y_1\ne y_2$, so it has an edge. Its attachments are $p,y_1,y_2$. With $D=\tau(H)-\tau(W)$,
\[
 \Phi(H)=\Phi(W)+18+20+2-2-15D .
\]
The set $\{v,a_1,x_1\}$ shows $D\le3$. If $p$ is used in $W$, then $\{v,a_1\}$ shows $D\le2$. If $y_1$ or $y_2$ is used in $W$, then $\{a_1,x_2\}$ shows $D\le2$. In these cases $\Phi(H)\ge38-30>0$. So $D=3$, no attachment is used in $W$, and $\Phi(W)=7$. Let $d$ be the degree of $y_1$ in $W$. It is at most 2, and it is 1 if $p=y_1$. Lemma~\ref{l:unused} for $w=y_1$ reads $\Phi'+(4d-2r-2i)+5i=2$ with nonnegative terms. So $i=0$ and $\Phi'+4d-2r=2$. The \emph{contacts} of a component of $W-y_1$ are its neighbours of $y_1$ in $W$. If a component has a single contact, it contains
an attachment other than $y_1$, since $H$ has no cut vertex. The $2d$ contacts are distinct, and every vertex of a component of $W-y_1$ is used in it because $\Phi'\le2$.
\begin{itemize}
\item $d=1$, $r=2$. Let $y_1bb'$ be the edge at $y_1$, with $b$ and $b'$ in different components. Each contains one of $p,y_2$, so $p\ne y_1,y_2$. Say $p$ lies with $b$, and $y_2$ with $b'$. A $\tau$-set of the first component with $p$ and one of the second with $b'$ form a transversal of $W$ of size $\tau(W-y_1)=\tau(W)$. So $p$ is used in $W$, a contradiction.
\item $d=2$, $r=4$. Four components with one contact each need four attachments other than $y_1$. There are at most two.
\item $d=2$, $r=3$, $\Phi'=0$. The numbers of contacts are $1,1,2$. The first two components contain $p$ and $y_2$, respectively; call them $C_p$ and $C_y$. The third, $C_0$, contains no attachment. If its two contacts lay in one edge at $y_1$, then $y_1$ would be a cut vertex of $H$. So the edges at $y_1$ are $y_1bg$ and $y_1b'g'$ with $b\in C_p$, $b'\in C_y$ and $g,g'\in C_0$. A $\tau$-set of $C_p$ with $p$, one of $C_0$ with $g$ and one of
$C_y$ with $b'$ show that $p$ is used in $W$, a contradiction.
\item $d=1$, $r=1$, $\Phi'=0$. Then $W-y_1$ is tight. Let $y_1bb'$ be the edge at $y_1$. By linearity $b,b'$ are nonadjacent in $W-y_1$, and $y_2\ne b,b'$ since $vy_1y_2$ is an edge. If $y_2$ were compatible with $b$ or $b'$ in $W-y_1$, it would be used in $W$. So $y_2$ is incompatible with both. By Lemma~\ref{l:samepiece} the three vertices lie in one piece $Q$ of $W-y_1$, and $y_2$ is incompatible with $b$ and with $b'$ in $Q$. This is the last alternative of
the proposition, with $y=y_2$.
\end{itemize}

\medskip\noindent\textbf{Case 3: $x_1x_2p$ is an edge and $x_1$ has degree $3$ in $H$} (the case of $x_2$ is symmetric). Let $x_1bb'$ be the third edge at $x_1$. In $H-x_1$ the ends $v,a_1,x_2$ are joined. Two of them form a pair, so $x_1$ does not have pattern (1,1,1). By $(\ast)$ it has pattern (2,4), and the component with two ends contains $p$ and one of $b,b'$, say $b$. By (R1) it is a single edge $pbl'$ with $l'$ a leaf of $H$. So $p$ and $b$ have degree
2. The ends $y_1,y_2$ of $v$ lie in the component of $v$, so $p\ne y_1,y_2$.

If $x_2$ also had degree 3, then by the same argument the component with two ends of $H-x_2$ would be the single edge at $p$ other than $x_1x_2p$, namely $pbl'$. Its second end is not the leaf $l'$, so it is $b$. But $b$ is adjacent to $x_1$, which would then lie in this component. So $x_2$ has degree 2.

Let $U$ be $H$ without the nine vertices $v,a_1,a_2,l,x_1,x_2,p,b,l'$. Exactly seven edges are removed, the attachments of $U$ are $b',y_1,y_2$ (possibly $b'=y_j$), and
\[
 \Phi(H)=\Phi(U)+27+28+2-2c(U)-15D',\qquad D'=\tau(H)-\tau(U).
\]
The set $\{v,a_1,x_1,p\}$ shows $D'\le4$. If $y_1$ or $y_2$ is used in $U$, then $\{x_1,a_2,p\}$ shows $D'\le3$. If $b'$ is used, then $\{v,a_1,p\}$ does. In these cases $\Phi(H)\ge57-6-45>0$. So no attachment is used in $U$, every component $C$ of $U$ has $\Phi(C)\ge5$, and $\Phi(H)\ge\sum_C(\Phi(C)-2)-3$. Hence $U$ is connected and $\Phi(U)=5$. It contains $y_1\ne y_2$, so it has an edge. Lemma~\ref{l:unused} for
$w=y_1$ gives $\Phi'+(4d-2r-2i)+5i=0$: each component of $U-y_1$ is tight and has one contact, and so contains one of the at most two attachments $b',y_2$ other than $y_1$. There are $2d$ components, so $d=1$, $b'\ne y_1,y_2$, and the edge at $y_1$ is $y_1gg'$ with $g$ in the component of $b'$ and $g'$ in that of $y_2$. A $\tau$-set of the first with $b'$ and one of the second with $g'$ show that $b'$ is used in $U$, a contradiction.

\subsection{No vertex of pattern (2,4)}
By $(\ast)$ there is a vertex $v$ of pattern (1,1,1), with edges $va_ix_i$, $P_1=a_1a_2a_3$, and $x_1x_2x_3$ not an edge.

\emph{Each $x_i$ has degree 2 in $H$.} It is not isolated in $P_2$, which is connected with $\Phi(P_2)=2$. If $x_1$ had degree 3, the pair $v,a_1$ would lie in one component of $H-x_1$, since $a_1a_2a_3$ and $va_2x_2$ are edges. Then $x_1$ would not have pattern (1,1,1).

So $x_i$ is a leaf of $P_2$. Let $e_i$ be the edge of $P_2$ that contains it.

\emph{Any two of the $e_i$ intersect.} Suppose that $e_1\cap e_2=\emptyset$. The vertices $x_1,x_2$ are nonadjacent and incompatible in $P_2$, and $P_2/x_1x_2$ is linear with the same number of edges. Since $\Phi(P_2)=2$, Lemma~\ref{l:ident} shows that it contains an $F_7$. This $F_7$ uses both edges at the new vertex, which has degree 2 in it. As before we may write $e_1=x_123$, $e_2=x_2u4$, with edges $456$, $u25$, $u36$ of $P_2$.
Now $u$ has degree 3. In $H-u$ the vertices $4,5,6$ are joined, and $x_2,2,3$ are joined through $v$ and $x_1$. So the triples at $u$ are $456$ and $x_223$, and the second is not an edge because $2,3$ lie in $e_1$. By (R2) $456$ is a whole component of $H-u$, and by the previous paragraph for $u$ the vertices $2,3$ have degree 2. So all edges that meet
$\{v,a_1,a_2,a_3,x_1,x_2,2,3,4,5,6,u\}$ are known: they are $a_1a_2a_3$, the three edges $va_ix_i$ and $e_1,e_2,456,u25,u36$. The vertex $x_3$ is a leaf of $P_2$, while $2,3,4,5,6,u$ have degree at least 2 in $P_2$, so $x_3$ is not in this set, and $e_3$ is disjoint from the set. So $x_3$ is a cut vertex, a contradiction.

It remains to go through the position of the $e_i$. They are not all equal, since $x_1x_2x_3$ is not an edge.
\begin{itemize}
\item $e_1=e_2=x_1x_2p$ and $e_3\ne e_1$. Since $x_1,x_2$ are leaves of $P_2$, $e_3=x_3pq$. If $p$ had degree 3, its pair $x_1,x_2$ would lie in one component of $H-p$, joined through $v$, so $p$ would not have pattern (1,1,1). So $p$ has degree 2, and $q$ has degree 1, since otherwise it would be a cut vertex. Then $(n,m)=(9,6)$, $\{v,a_1,p\}$ is a transversal, and $\Phi(H)\ge8$.
\item The $e_i$ are distinct and share a vertex: $e_i=x_ipq_i$. Then $p$ has degree 3 and pattern (1,1,1). The $x_i$ are joined through $v$, so the triples are $x_1x_2x_3$ and $q_1q_2q_3$. The first is not an edge, so by (R2) the second is a whole component. Then $(n,m)=(11,8)$, $\{v,a_1,p,q_1\}$ is a transversal, and $\Phi(H)\ge7$.
\item The $e_i$ are distinct and pairwise intersect in three different vertices: $e_1=x_1p_2p_3$, $e_2=x_2p_1p_3$, $e_3=x_3p_1p_2$. If $p_3$ had degree 3, its pairs $x_1,p_2$ and $x_2,p_1$ would lie in one component of $H-p_3$, joined through $v$ and $e_3$, so it would not have pattern (1,1,1). The same holds for $p_1,p_2$. So all $p_i$ have degree 2, and $H$ has the ten vertices $v,a_i,x_i,p_i$ and seven edges.
Then $H\cong T$ by the map $v,a_i,x_i,p_i\mapsto 0,i,3+i,6+i$.
\end{itemize}
The first two items contradict $\Phi(H)=0$. This proves Proposition~\ref{p:rest}.\qed

\section{The computation and the end of the proof}\label{sec:comp}

The program starts with $\LL=\{\text{single edge},T,Z\}$. In each round it applies (O1), (O2) and (O3) to all choices of members of the current list that it has not treated before, with all choices of the new edges or of the identification. It keeps the results that are in $\A$, are tight and have no splitting edge, up to isomorphism. It stops when a round gives nothing new. Then it runs two checks on every member $Q$ of the final list:
\begin{itemize}
\item[(a)] no three disjoint pairs of nonadjacent vertices of $Q$ exist such that no $\tau$-set of $Q$ meets all three and $Q$ with a new vertex joined to the three pairs is in $\A$;
\item[(b)] no vertex $y$ of $Q$ is incompatible with two nonadjacent vertices $b,b'$.
\end{itemize}
The first round adds seven graphs to the three it starts with, the second adds six, and the third adds none. The result is the list in Table~\ref{tab:list}. Both checks hold for all 16 graphs.

\begin{proof}[End of the proof of Theorem~\ref{thm:main}]
Suppose that some primitive graph is not in the final list, and let $H$ be one with $n+m$ minimum. By minimality all smaller primitive graphs are in the list. $H$ is not a single edge. By Proposition~\ref{p:ops} and closure, $H$ does not come from (O1), (O2) or (O3), so it has no vertex of type (T3). If it has a vertex of type (T1), then $H-v$ is a member $Q$ of the list and contradicts (a). So Proposition~\ref{p:rest} applies. $H$ is not $T$ or $Z$,
so there is a primitive $Q$ as described there. It is a proper subgraph of $H$, so $n+m$ is smaller for $Q$ and $Q$ is in the list, which contradicts (b). So the list is complete. All members satisfy $2\tau-m=1$. The rest was proved in Section~\ref{sec:trees}.
\end{proof}

\subsection*{Checks}
The proof depends on Theorem~\ref{thm:ou}, on the Berge--Tutte formula and on this one computation. In (O1) and (O2) the program does not try all placements one by one. It groups the placements within one member by the sets of new edges that $\tau$-sets of the member can meet, and discards the combinations for which some $\tau$-set meets all new edges, since these have $\tau(H)=\tau(H-v)$. In (O3) let $e$ be the removed edge of $D$. For $S\subseteq e$ let $\tau_{D-e}(S)$ and $\tau_C(S)$ be the minimum sizes of transversals of $D-e$ and of $C$ that contain $S$, after the identification. Then
\[
 \tau(H)=\min_{S\subseteq e}\bigl(\tau_{D-e}(S)+\tau_C(S)-|S|\bigr).
\]
Uniting two such transversals gives $\le$, and restricting a $\tau$-set of $H$ to both sides, with $S$ its intersection with $e$, gives $\ge$. The program keeps the identifications for which this minimum is $\tau(D)+\tau(C)-1$, which is the condition $\Phi(H)=0$. For every graph that it keeps, $\tau$ is recomputed from the edges. Isomorphism is decided by
canonical forms from nauty~\cite{nauty}, a trusted input. The following tests are independent of the case analysis.
\begin{itemize}
\item The census described in~\cite{census}, with data at \href{https://doi.org/10.5281/zenodo.25184124}{doi:10.5281/zenodo.25184124}, contains all $2{,}602{,}463$ connected graphs in $\C$ with at least two edges and at most 13 vertices. By its stored values of $\tau$, which were checked there by brute force, none has $\Phi<0$ and six have $\Phi=0$. For these six we recomputed $\tau$. They are the five graphs with $(10,7,4)$ of Table~\ref{tab:list}, and one with $(9,4,3)$, which has a splitting edge. The census contains only sparse graphs.
\item Without the restriction to sparse graphs, nauty's \texttt{genbg} lists $56{,}426$ connected linear 3-graphs with $3\le n\le11$. Of these, $31{,}742$ contain no $F_7$. We computed $\tau$ for each of them. None has $\Phi<0$, and those with $\Phi=0$ are the single edge and the six graphs just described. We made no such search for $n\ge12$. There, tight graphs that are not sparse are excluded only by the proof and the computation above.
\item The five graphs with $(10,7,4)$ are isomorphic to the five that Ouahchi lists.
\item On random placements with members of all three sizes, the grouped test of (O1) and (O2) agrees with a direct computation from the $\tau$-sets and with $\tau$ of the finished graph (312 cases), and the formula for $\tau$ used in (O3) agrees with $\tau$ of the finished graph (120 cases). The program should discard almost all random placements, and it does: 9 of the 312 and none of the 120 pass the test for $\tau$. We therefore also took the listed graphs apart along (O1), (O2) and (O3) in every possible way. Each of the resulting 12, 6 and 160 placements passes and gives back the graph. Only the single edge, $T$ and $Z$ have no such decomposition. The routines for $\tau$ and $F_7$ agree with brute force on 24 small graphs, 17 of which contain an $F_7$.
\end{itemize}

\section{Availability}
The program, the list and the checks are at \companion. 

\subsection*{Use of AI}
The proof, the program and the text were produced by AI agents (Claude, Anthropic) under the direction of the author, who chose the problem and takes responsibility for the result. Drafts of the proof were attacked by separate AI reviewers (Claude, and GPT-6.3 Astra by OpenAI). Two of them found the same gap, a missing pattern in Lemma~\ref{l:T2}, which was then repaired. No human expert has refereed the proof.

\subsection*{Acknowledgements}
We thank A.~Ouahchi, H.~Turcotte, R.~Iqbal and Pan Arabica Systems, whose public proofs and notes this work builds on.

\end{document}